\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\PSH}{\operatorname{PSH}}

\DeclareMathOperator{\interior}{int}

\usepackage{tikz}
\usepackage{array}
\title[Complete K\"ahler open subsets]{Complete K\"ahler open subsets of complex manifolds}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 28, 2026}
\begin{document}
\begin{abstract}
In an earlier paper, we proved that a bounded domain in $\mathbb{C}^n$ with a complete K\"ahler metric is a pseudoconvex domain minus a pluripolar set.
We extend this theorem to open subsets of an arbitrary complex manifold $X$.
Let $D\subset X$ be an open subset with a complete K\"ahler metric, and let $\widehat D$ be the smallest locally Stein open subset of $X$ that contains $D$.
We show that $\widehat D\setminus D$ is locally pluripolar in $\widehat D$.
Moreover, the K\"ahler form extends by zero to a closed positive current on $\widehat D$, and all plurisubharmonic functions on $D$ extend to $\widehat D$.
We apply these results to compact manifolds $X$ that are bimeromorphic to compact K\"ahler manifolds.
If $\widehat D=X$ and $X\setminus D$ contains no compact analytic subset of positive dimension, then $X$ is K\"ahler, and the classes of the extensions of complete K\"ahler forms on $D$ are exactly the K\"ahler classes of $X$.
On compact complex surfaces, no assumption other than $\widehat D=X$ is needed.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:introduction}

A complete K\"ahler metric on an open subset $D$ of a complex manifold $X$ restricts the boundary of $D$.
Diederich and Pflug \cite[Theorem~1]{DP81} proved that if $D$ is a domain with such a metric and $D=\interior\overline D$, then $D$ is \emph{locally Stein}, that is, every point of $X$ has an open neighborhood $V$ such that every connected component of $D\cap V$ is a Stein manifold.
The condition $D=\interior\overline D$ cannot be omitted.
For example, a punctured ball in $\C^n$, $n\ge2$, is not locally Stein, but it has a complete K\"ahler metric by a theorem of Grauert \cite[Satz~A]{Gr56}.
Here, the set $\interior\overline D\setminus D$ consists of the removed point.
For general $D$, Diederich and Pflug \cite[p.~197]{DP81} proposed to study the influence of this exceptional set.

In \cite[Theorem~1.2]{A26}, we proved that a bounded domain in $\C^n$ with a complete K\"ahler metric is a pseudoconvex domain minus a pluripolar set.
In this paper, we prove that in every complex manifold, an open set $D$ with a complete K\"ahler metric is a locally Stein open set minus a locally pluripolar set.
We apply this to compact manifolds.

\subsection{Results}\label{subsec:results}

A \emph{complete K\"ahler form} on an open set $D\subset X$ is a K\"ahler form whose Riemannian distance is complete on every connected component of $D$.
It is the K\"ahler form of a \emph{complete K\"ahler metric}.
A set $E\subset X$ is \emph{locally pluripolar} if every point of $X$ has a connected open neighborhood $V$ with a plurisubharmonic function $v\not\equiv-\infty$ on $V$ such that $E\cap V\subset\{v=-\infty\}$.
For every open set $D\subset X$ there is a smallest locally Stein open subset of $X$ that contains $D$ (\cref{lem:hull}).
We denote it by $\widehat D$.

\begin{theorem}\label{thm:structure}
Let $X$ be a complex manifold, $D\subset X$ an open set, and $\omega$ a complete K\"ahler form on $D$.
Then $D\subset\widehat D\subset\interior\overline D$, and the following statements hold.
\begin{enumerate}
\item\label{it:str-polar} The set $\widehat D\setminus D$ is locally pluripolar in $\widehat D$, and every connected component of $\widehat D$ contains exactly one connected component of $D$.
\item\label{it:str-current} The coefficients of $\omega$ in local coordinates are locally integrable on $\widehat D$, and the extension $\widetilde\omega$ of $\omega$ by zero is a closed positive current on $\widehat D$.
\item\label{it:str-functions} Every plurisubharmonic function on $D$ extends uniquely to a plurisubharmonic function on $\widehat D$, and every holomorphic function on $D$ extends uniquely to a holomorphic function on $\widehat D$.
\end{enumerate}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
  \draw[rounded corners=6pt] (-4.2,-1.7) rectangle (4.2,1.7);
  \fill[black!12] plot[smooth cycle,tension=0.8] coordinates {(-3,0) (-1.8,1.1) (0.2,0.95) (2.2,1.2) (3.1,0.1) (1.9,-1.1) (-0.3,-0.95) (-2,-1.15)};
  \draw plot[smooth cycle,tension=0.8] coordinates {(-3,0) (-1.8,1.1) (0.2,0.95) (2.2,1.2) (3.1,0.1) (1.9,-1.1) (-0.3,-0.95) (-2,-1.15)};
  \draw[line width=1.2pt] (0.5,-0.98) .. controls (0.35,-0.4) and (0.7,0.3) .. (0.55,0.98);
  \fill (-1.8,0.35) circle (1.7pt) (-1.3,-0.35) circle (1.7pt) (-0.8,0.2) circle (1.7pt) (2,0.3) circle (1.7pt);
  \node at (-2.25,-0.35) {$D$};
  \node[right] at (0.6,-0.15) {$H$};
  \node at (3.8,-1.35) {$X$};
\end{tikzpicture}
\caption{The sets of \cref{thm:structure} (schematic).
The gray region is $\interior\overline D$, which we assume to be locally Stein, and $D$ is the gray region without the dots and the curve $H$, which stands for a complex hypersurface.
The set $\widehat D$ is the gray region without $H$.
The K\"ahler form and the functions extend across the dots.
The curve $H$ is not in $\widehat D$, because the complement of a hypersurface is already locally Stein.}
\label{fig:sets}
\end{figure}

The set $\interior\overline D\setminus D$ can be larger than $\widehat D\setminus D$, for example if $D$ is the complement of a complex hypersurface (\cref{fig:sets}).
If $D=\interior\overline D$, then \cref{thm:structure} gives $D=\widehat D$, which is the theorem of Diederich and Pflug.

As a consequence, every $L^2$ extension theorem on $\widehat D$ with plurisubharmonic weights holds on $D$ with the same constant (\cref{prop:l2}).

Let $X$ be compact.
If $\widehat D=X$, then the current $\widetilde\omega$ of \cref{thm:structure} is defined on all of $X$.
We write $[\widetilde\omega]$ for its class in the Bott--Chern cohomology group $H^{1,1}_{BC}(X,\R)$, the space of smooth closed real $(1,1)$-forms modulo the forms $i\partial\bar\partial f$ with smooth real functions $f$.
It is the class of the smooth forms that differ from $\widetilde\omega$ by a current $i\partial\bar\partial\psi$.
A \emph{K\"ahler class} is a class that contains a K\"ahler form, and $X$ is in \emph{Fujiki's class $\mathcal C$} if it is bimeromorphic to a compact K\"ahler manifold \cite[p.~2]{CT15}.

\begin{theorem}\label{thm:classes}
Let $X$ be a compact connected complex manifold of dimension $n\ge2$ in Fujiki's class $\mathcal C$.
Let $D\subset X$ be an open set that has a complete K\"ahler form, with $\widehat D=X$, such that $X\setminus D$ contains no compact analytic subset of positive dimension.
Then the following statements hold.
\begin{enumerate}
\item\label{it:cl-kahler} The manifold $X$ is K\"ahler.
\item\label{it:cl-class} For every complete K\"ahler form $\omega$ on $D$, the class $[\widetilde\omega]$ is a K\"ahler class, and $\int_D\omega^n\le\int_X[\widetilde\omega]^n$.
\item\label{it:cl-all} Let $\alpha$ be a K\"ahler class on $X$. Then $\alpha=[\widetilde\omega]$ for a complete K\"ahler form $\omega$ on $D$, and the supremum of $\int_D\omega^n$ over all these forms is $\int_X\alpha^n$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:surfaces}
Let $X$ be a compact connected complex surface, and let $D\subset X$ be an open set that has a complete K\"ahler form.
If $\widehat D=X$, then $X$ is K\"ahler, and \ref{it:cl-class} and \ref{it:cl-all} of \cref{thm:classes} hold.
\end{theorem}

The equality $\widehat D=X$ holds if $X\setminus D$ has $(2n-2)$-dimensional Hausdorff measure zero (\cref{lem:small}).
Hence \cref{thm:surfaces} implies that a compact surface that is not K\"ahler has no complete K\"ahler metric on the complement of a closed set of two-dimensional Hausdorff measure zero (\cref{cor:small}).

The hypothesis on analytic subsets in \cref{thm:classes} cannot be omitted.
In \cref{ex:hypothesis}, we give two threefolds $X$ in Fujiki's class $\mathcal C$ for which $\widehat D=X$ and $X\setminus D$ is a smooth rational curve.
The first is projective, but $[\widetilde\omega]$ is not a K\"ahler class for some $\omega$, and the second is not K\"ahler.

If $\widehat D=X$ and $X\setminus D$ has a Stein open neighborhood, then the closedness of $\widetilde\omega$ can also be obtained from \cref{thm:structure} for open subsets of $\C^m$ (\cref{rem:stein}).
This is the case in all examples of \cref{thm:classes} that we know.

If $D=\interior\overline D$, then \cref{thm:structure} is due to Diederich and Pflug \cite[Theorem~1]{DP81}, and part~\ref{it:str-polar} for Reinhardt domains is due to Grauert \cite[Satz~11]{Gr56}.
We proved the case of bounded domains in $\C^n$ in \cite[Theorem~1.2 and Corollary~1.3]{A26}.
If $X$ is a connected Stein manifold of dimension at least two and $X\setminus D$ is a compact complete pluripolar set, then the extension of plurisubharmonic functions in part~\ref{it:str-functions} is due to Wang \cite[Theorem~1.2]{Wan23}.
If $X\setminus D$ is finite, then part \ref{it:cl-kahler} of \cref{thm:classes} is due to Miyaoka \cite{Mi74}.
To our knowledge, the other statements of \cref{thm:structure,thm:classes,thm:surfaces} are new.

\subsection{Method of proof}\label{subsec:method}

We regard the K\"ahler form $\omega$ as a closed positive current on $D$ and ask where its extension by zero is closed.

\emph{The largest set to which everything extends.}
The theorem of \cite{A26} applies to $D$ in every coordinate ball $B$, but the smallest Stein open subset of $B$ that contains $D\cap B$ can be smaller than $\widehat D\cap B$ (\cref{ex:local}).
We therefore do not construct $\widehat D$ from local pieces.
Instead, let $G$ be the largest open subset of $\interior\overline D$ such that the extension of $\omega$ by zero is a closed current on $G$ and every plurisubharmonic function on $D$ extends to $G$.
We show that $G$ is locally Stein.
Then $\widehat D\subset G$, because $\widehat D$ is the smallest locally Stein open set that contains $D$, and the extensions to $G$ restrict to $\widehat D$.
The set $G$ can be larger than $\widehat D$ (\cref{ex:blow-up}), but the two sets are equal if $\widehat D$ is Stein (\cref{prop:equal}).

\emph{Completeness.}
Since $\omega$ is complete, there are functions with compact support in $D$ that converge to $1$ on $D$ and whose gradients, measured in the metric $\omega$, tend to zero.
Near a point where $\omega$ has finite mass, their Euclidean Dirichlet integrals tend to zero as well.
Hence the complement of $D$ has capacity zero there with respect to the Dirichlet integral.
This has two consequences.
Where the extension of $\omega$ is closed, the complement of $D$ is pluripolar.
Where moreover the function $\max(u,0)$ has finite Dirichlet integral, a plurisubharmonic function $u$ on $D$ extends.

\emph{A boundary point of $G$.}
Suppose that $G$ is not locally Stein.
Then there are analytic discs in $G$ that approach a point $p\notin G$ while their boundaries stay away from the complement of $G$.
They give a function $q$ near $p$ with $q(p)>0$ that is negative on the part of a small sphere about $p$ outside $G$, and that is strictly plurisubharmonic at least on many complex planes of dimension two.
By Stokes' theorem, applied to a convex function of $q$, the mass of $\omega$ near $p$ is at most a constant times its mass on a compact subset of $G$, where it is finite.
The same argument for $dd^c(\max(u,0)^2)$ bounds the Dirichlet integral of $\max(u,0)$.
Hence $\omega$ and all functions $u$ extend to a neighborhood of $p$, contrary to the choice of $G$.
This argument is that of \cite{A26}, carried out in a coordinate ball.
It uses that $u$ is defined on all of $D$, because then $u$ extends to $G$ and is bounded above on the compact subset.

\emph{From the current to K\"ahler classes.}
Let $X$ be compact and $\widehat D=X$.
Then $\widetilde\omega$ is a closed positive current on $X$ that is smooth on $D$.
By a theorem of Demailly, it is a limit of closed currents in the class $[\widetilde\omega]$ with small negative part and analytic singularities.
Under the hypothesis of \cref{thm:classes}, these currents are singular only at finitely many points of $X\setminus D$, and they can be made smooth there, so $[\widetilde\omega]$ is nef (see \cite[Corollary~6.4]{Dem92}).
An analytic subset of positive dimension meets $D$, where $\widetilde\omega$ is a K\"ahler form, and therefore $[\widetilde\omega]$ has a positive integral over it.
A theorem of Collins and Tosatti \cite[Theorem~1.1]{CT15} then gives a K\"ahler form in the class $[\widetilde\omega]$.
Conversely, let $\kappa$ be a K\"ahler form on $X$, and let $\theta$ be a smooth form in $[\widetilde\omega]$.
For small $t>0$, the form $\kappa-t\theta+t\omega$ on $D$ is a complete K\"ahler form, and the class of its extension is $[\kappa]$.
For surfaces, a theorem of Boucksom \cite[Section~4.4.2]{Bou02} shows first that $X$ is K\"ahler, because $\widetilde\omega$ is a K\"ahler form on $D$.

\subsection{Relation to earlier work}\label{subsec:earlier}

\emph{Complete K\"ahler metrics and local Steinness.}
Grauert \cite[Satz~A]{Gr56} proved that the complement of a closed analytic subset of a Stein manifold has a complete K\"ahler metric, and he described the Reinhardt domains with such metrics \cite[Satz~11 and Satz~B]{Gr56}.
Ohsawa \cite{Oh80b} proved that a domain with a complete K\"ahler metric is pseudoconvex if its boundary is of class $C^1$, and Diederich and Pflug \cite[Theorem~1]{DP81} weakened this condition to $D=\interior\overline D$.
For arbitrary $D$, they proved that $D$ is locally Stein if it is locally Stein at the points of $\interior\overline D\setminus D$ \cite[Theorem~3]{DP81}.
\Cref{thm:structure} makes no assumption at these points.
Diederich and Forn\ae ss \cite{DF82,DF84} asked for the nature of the sets $\interior\overline D\setminus D$, and they studied real-analytic subsets and smooth submanifolds with complete K\"ahler complements.
In a survey, Diederich \cite[p.~75]{Di86} asked this question for relatively compact domains in complex manifolds, and he called it an open question whether arbitrary sets of this kind can be characterized by simple geometric properties \cite[p.~83]{Di86}.

\emph{The smallest locally Stein open set.}
Docquier and Grauert \cite[Satz~12]{DG60} proved that intersections of Stein domains over a Stein manifold are Stein, and Hirschowitz \cite[Lemme~1.8]{Hi74} constructed a locally pseudoconvex envelope over every complex manifold.
This envelope is a domain over $X$ and can have several sheets, whereas $\widehat D$ is a subset of $X$.
A locally Stein open subset need not be Stein, by an example of Grauert in a torus \cite[(4.9)]{Siu78}.
On Grassmannians, every locally Stein open subset other than the whole space is Stein \cite[Remarque~4.2]{Hi75}, so there $\widehat D$ is Stein or the whole Grassmannian.

\emph{K\"ahler metrics on complements in compact manifolds.}
Miyaoka \cite{Mi74} proved that a compact manifold is K\"ahler if the complement of a point is K\"ahler.
Alessandrini \cite{Al98} and Alessandrini and Bassanelli \cite{AB08} studied compact manifolds that are K\"ahler outside an analytic subset, in particular outside a curve.
Their metrics need not be complete.
In \cref{thm:classes}, the metric is complete, but the set $X\setminus D$ need not be analytic.
By a theorem of Harvey \cite[Theorem~6]{Ha74}, a K\"ahler form on $X\setminus E$ extends by zero to a closed current if the closed set $E$ has $(2n-3)$-dimensional Hausdorff measure zero.
In \cref{thm:structure}, the metric is complete, and nothing is assumed about the measure of $\widehat D\setminus D$.

\emph{Classes of positive currents.}
Demailly \cite[Corollary~6.4]{Dem92} proved that the class of a closed positive $(1,1)$-current is nef if its Lelong numbers vanish outside a countable set.
Demailly and P\u{a}un \cite{DP04} characterized the K\"ahler classes of a compact K\"ahler manifold by the integrals over analytic subsets, and Collins and Tosatti \cite{CT15} extended this to nef classes on manifolds in Fujiki's class $\mathcal C$.
Boucksom \cite{Bou02} proved the inequality in \cref{fact:volume} and that a compact surface is K\"ahler if it carries a closed positive $(1,1)$-current $T$ whose absolutely continuous part satisfies $\int_XT_{ac}^2>0$.
These results concern a given closed current on $X$.
\Cref{thm:structure} provides such a current for every complete K\"ahler form on $D$, and \cref{thm:classes} shows that the classes obtained in this way are exactly the K\"ahler classes of $X$.

\subsection{Outline}\label{subsec:outline}

\Cref{sec:preliminaries} constructs $\widehat D$ and quotes the statements of \cite{A26} that we use.
\Cref{sec:structure} proves \cref{thm:structure}.
\Cref{sec:comparison} compares $\widehat D$ with $G$ and transfers $L^2$ extension theorems from $\widehat D$ to $D$.
\Cref{sec:compact} proves \cref{thm:classes} and shows that its hypothesis on analytic subsets is needed.
\Cref{sec:surfaces} proves \cref{thm:surfaces}.

\subsection{Notation}\label{subsec:notation}

Manifolds are second countable and need not be connected.
Plurisubharmonic functions can be identically $-\infty$ on connected components of the set on which they are defined.
We put $d^c=\frac i2(\bar\partial-\partial)$, so that $dd^c=i\partial\bar\partial$.
The letter $D$ denotes the open set with the complete K\"ahler form $\omega$, and $\widehat D$ is the smallest locally Stein open set that contains $D$.
A tilde denotes the extension of a form by zero.
Hausdorff measures on a manifold are taken with respect to a Riemannian metric, and whether they are zero does not depend on the metric.

\subsection{AI disclosure}\label{subsec:ai}

The proofs of the main results were found with Claude Fable~5.2 and Claude Opus~5.6.
The text, the comparison with the literature and checks of the arguments were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research and is responsible for the submission.
\section{Preliminaries}\label{sec:preliminaries}

This section fixes conventions, constructs the open set $\widehat D$, and states the results on open subsets of $\C^n$ that the proof of \cref{thm:structure} uses.

\subsection{Conventions}\label{subsec:conventions}

We use the conventions of \cite[Section~2.1]{A26}.
A \emph{coordinate ball} in a complex manifold $X$ is an open subset with a biholomorphic map onto a ball in $\C^n$, with which we identify it.
Let $\beta=dd^c\lvert z\rvert^2$ be the standard K\"ahler form of $\C^n$, and let $dV$ be the Lebesgue measure.
For real $(1,1)$-forms, $\alpha\le\alpha'$ means that $\alpha'-\alpha$ is positive.
The coefficients of a positive $(1,1)$-form $\omega$ on an open set $O'$ are locally integrable in an open set $O\supset O'$ of $\C^n$ if and only if $\int_{K\cap O'}\omega\wedge\beta^{n-1}<\infty$ for every compact set $K\subset O$.
In this case, the extension of $\omega$ by zero is a positive current on $O$.
For a real function $a$, we have
\begin{equation}\label{eq:gradient-trace}
da\wedge d^ca\wedge\beta^{n-1}=2^{n-2}(n-1)!\,\lvert\nabla a\rvert^2\,dV .
\end{equation}

A subset of $\C^n$ is \emph{pluripolar} if it is contained in $\{v=-\infty\}$ for a plurisubharmonic function $v\not\equiv-\infty$ on $\C^n$.
By Josefson's theorem \cite{Jo78}, a subset of $\C^n$ is pluripolar if and only if it is locally pluripolar.
Countable unions of pluripolar sets are pluripolar, and pluripolar sets have measure zero.
For a subset of a complex affine subspace of $\C^n$, the word refers to the subspace.

We write $\PSH(O)$ for the set of plurisubharmonic functions on $O$.
Two plurisubharmonic functions that agree almost everywhere are equal.
If $v\in\PSH(\C^n)$ and $v\not\equiv-\infty$, then the convolutions of $v$ with radial smoothing kernels are smooth and plurisubharmonic, and they decrease to $v$.
We call them the \emph{regularizations} of $v$.

\subsection{The smallest locally Stein open set}\label{subsec:hull}

We show that every open subset of a complex manifold is contained in a smallest locally Stein open subset.
By a \emph{Stein open set} in a complex manifold, we mean an open subset each of whose connected components is a Stein manifold.
An open set $\Omega\subset X$ is locally Stein if every point of $X$ has an open neighborhood $V$ such that $\Omega\cap V$ is a Stein open set.
We use three facts.
The intersection of two Stein open sets is Stein, because it is a closed submanifold of their product.
A locally Stein open subset of a Stein manifold is Stein, by a theorem of Docquier and Grauert (\cite[Satz~10]{DG60}, \cite[Theorem~4.3]{Siu78}).
The interior of an intersection of pseudoconvex open subsets of $\C^n$ is pseudoconvex \cite[Chapter~I, Proposition~7.3]{Dem}.

\begin{lemma}\label{lem:hull}
Let $X$ be a complex manifold.
\begin{enumerate}
\item\label{it:hull-test} An open set $\Omega\subset X$ is locally Stein if and only if $\Omega\cap U$ is Stein for every Stein open set $U\subset X$.
\item\label{it:hull-exists} Let $D\subset X$ be an open set, and let $\widehat D$ be the interior of the intersection of all locally Stein open subsets of $X$ that contain $D$. Then $\widehat D$ is locally Stein, and it is the smallest locally Stein open subset of $X$ that contains $D$.
\item\label{it:hull-stein} If $X$ is a Stein manifold, then $\widehat D$ is the smallest Stein open subset of $X$ that contains $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:hull-test}
Let $\Omega$ be locally Stein and let $U\subset X$ be a Stein open set.
Let $x\in U$.
There is an open neighborhood $V$ of $x$ in $X$ such that $\Omega\cap V$ is Stein, and there is a Stein open neighborhood $V'\subset V\cap U$ of $x$.
Then $(\Omega\cap U)\cap V'=(\Omega\cap V)\cap V'$ is Stein.
Hence $\Omega\cap U$ is a locally Stein open subset of $U$, and it is Stein by the theorem of Docquier and Grauert.
The converse holds because every point of $X$ has a Stein open neighborhood.

\ref{it:hull-exists}
The manifold $X$ is locally Stein in itself, so the intersection is taken over a nonempty family $(\Omega_i)$.
Let $U\subset X$ be a coordinate ball.
By \ref{it:hull-test}, the sets $\Omega_i\cap U$ are pseudoconvex in the coordinate of $U$.
Since $U$ is open, $\widehat D\cap U$ is the interior of $\bigcap_i(\Omega_i\cap U)$.
Hence it is pseudoconvex, and therefore Stein.
So $\widehat D$ is locally Stein.
It contains $D$, and it is contained in every $\Omega_i$.

\ref{it:hull-stein}
By \ref{it:hull-test} with $U=X$, and because intersections of two Stein open sets are Stein, an open subset of a Stein manifold is locally Stein if and only if it is Stein.
\end{proof}

For Stein manifolds, the existence of $\widehat D$ is contained in a theorem of Docquier and Grauert \cite[Satz~12]{DG60}.

\subsection{Statements on open subsets of affine space}\label{subsec:quoted}

We quote the statements of \cite{A26} that we use.
They concern an open subset $\Omega$ of $\C^n$ and do not refer to the largest open sets studied there.

\begin{lemma}[{\cite[Lemma~3.1]{A26}}]\label{fact:cutoff}
Let $\Omega\subset\C^n$ be an open set with a K\"ahler form $\omega$ that is complete on each connected component of $\Omega$.
Let $B$ be an open ball that meets $\Omega$ with $\int_{B\cap\Omega}\omega\wedge\beta^{n-1}<\infty$.
Then $B\setminus\Omega$ has measure zero, and every holomorphic function on $B\cap\Omega$ that is in $L^2(K\cap\Omega)$ for each compact set $K\subset B$ extends to a holomorphic function on $B$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~3.3]{A26}}]\label{fact:pluripolar}
Let $\Omega\subset\C^n$ be a bounded domain with a complete K\"ahler form $\omega$, let $O\subset\interior\overline\Omega$ be an open set, and let $T$ be a closed positive $(1,1)$-current on $O$ with $T=\omega$ on $O\cap\Omega$.
Then $O\setminus\Omega$ is pluripolar.
\end{lemma}

\begin{lemma}[{\cite[Lemma~3.4]{A26}}]\label{fact:energy}
The following statements hold.
\begin{enumerate}
\item\label{it:energy-inequality} Let $a\ge0$ be a locally bounded plurisubharmonic function on an open subset of $\C^m$. Then $a\in W^{1,2}_{\mathrm{loc}}$, and $2\,da\wedge d^ca\wedge\beta^{m-1}\le dd^c(a^2)\wedge\beta^{m-1}$ as measures.
\item\label{it:energy-extension} Let $\Omega\subset\C^n$ be a bounded domain with a complete K\"ahler form $\omega$, and let $B$ be an open ball with $\overline B\subset\interior\overline\Omega$ and $\int_{B\cap\Omega}\omega\wedge\beta^{n-1}<\infty$ such that $B\setminus\Omega$ is pluripolar. Let $u\in\PSH(\Omega)$ be a function for which $\max(u,0)$ has finite Dirichlet integral on $B\cap\Omega$. Then the restriction of $u$ to $B\cap\Omega$ extends to a plurisubharmonic function on $B$.
\end{enumerate}
\end{lemma}

\begin{lemma}[{\cite[Proposition~4.1]{A26}}]\label{fact:localization}
Let $W\subset\C^2$ be an open set and $A\subset W$ a relatively closed subset, and let $W\setminus A$ have a K\"ahler form that is complete on each connected component.
Let $V$ be an open ball with $\overline V\subset W$, and let $q$ be a smooth plurisubharmonic function on a neighborhood of $\overline V$ with $q<0$ on $A\cap\partial V$.
Then $A\cap V\cap\{q>0\}$ is pluripolar.
\end{lemma}

We also use Stokes' theorem on a \emph{two-plane}, that is, on a complex affine subspace of $\C^n$ of complex dimension two.
Let $W$ be an open subset of a two-plane, $T$ a closed positive $(1,1)$-current on $W$, and let $\theta$ and $w$ be real functions of class $C^2$ on $W$ such that $\operatorname{supp}\theta\cap\operatorname{supp}w$ is compact.
Then \cite[(6.1)]{A26}
\begin{equation}\label{eq:plane-stokes}
\int_W\theta\,dd^cw\wedge T=\int_Ww\,dd^c\theta\wedge T .
\end{equation}

Let $n\ge2$, and let $P\subset\C^n$ be a complex subspace of dimension two.
Let $\sigma_P$ be the pullback to $\C^n$ of the volume form of $P^\perp$ under the orthogonal projection.
For $n=2$, we put $\sigma_P=1$ and give the point $P^\perp=\{0\}$ the unit mass.
Let $\mu$ be a form of degree four with measurable coefficients on a Borel set $Z\subset\C^n$.
If the coefficients of $\mu$ are integrable, or if $\mu$ is nonnegative on all planes $y+P$, then Fubini's theorem gives
\begin{equation}\label{eq:slicing}
\int_Z\mu\wedge\sigma_P=\int_{P^\perp}\Bigl(\int_{Z\cap(y+P)}\mu\Bigr)\,dV_{P^\perp}(y) .
\end{equation}
Let $\mathcal P$ be a nonempty open set of two-dimensional complex subspaces of $\C^n$.
By \cite[(6.9)]{A26}, there are a finite set $\mathcal P'\subset\mathcal P$ and a number $\kappa>0$ such that every positive $(1,1)$-form $\mu$ satisfies
\begin{equation}\label{eq:finite-directions}
\sum_{P\in\mathcal P'}\mu\wedge\beta\wedge\sigma_P\ge\kappa\,\mu\wedge\beta^{n-1} .
\end{equation}
\section{Extension across the removed set}\label{sec:structure}

We prove \cref{thm:structure}.
We define an open set $G$ by the properties that $\widehat D$ is to have, and we show that $G$ is locally Stein.
Then $\widehat D\subset G$, and the properties pass from $G$ to $\widehat D$.

\subsection{The largest open set to which the form and the functions extend}\label{subsec:largest}

We define $G$ and describe $D$ in balls on which $\omega$ has finite mass.

\begin{definition}\label{def:largest}
Let $X$ be a complex manifold, $D\subset X$ an open set and $\omega$ a complete K\"ahler form on $D$.
Let $G$ be the union of all open sets $O\subset\interior\overline D$ with the following two properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:def-current} The coefficients of $\omega$ in local coordinates of $O$ are locally integrable on $O$, and the extension of $\omega|_{O\cap D}$ by zero is a closed current on $O$.
\item\label{it:def-psh} For every $u\in\PSH(D)$, there is a plurisubharmonic function on $O$ that is equal to $u$ on $O\cap D$.
\end{enumerate}
\end{definition}

The set $O=D$ has both properties, so $D\subset G\subset\interior\overline D$.
In \ref{it:def-psh}, the function $u$ is defined on all of $D$, and not only near $O$.
A plurisubharmonic function on the part of $D$ in a small ball need not extend, even if all plurisubharmonic functions on $D$ do (\cref{ex:blow-up}).

We first study the situation in a ball.

\begin{lemma}\label{lem:ball}
Let $X$, $D$ and $\omega$ be as in \cref{def:largest}, and let $n=\dim X\ge2$.
Let $B_0\subset X$ be a coordinate ball that meets $D$, and let $\omega_0$ be a complete K\"ahler form on $B_0$.
\begin{enumerate}
\item\label{it:ball-complete} The form $\omega+\omega_0$ is complete on each connected component of $D\cap B_0$.
\item\label{it:ball-connected} Let $B$ be an open ball with $\overline B\subset B_0$ in which $D$ is dense, such that $\int_{B\cap D}\omega\wedge\beta^{n-1}<\infty$. Then $B\cap D$ is contained in one connected component $D_1$ of $D\cap B_0$, and $B\subset\interior\overline{D_1}$.
\item\label{it:ball-polar} If, in addition, the extension of $\omega|_{B\cap D}$ by zero is closed on $B$, then $B\setminus D$ is pluripolar.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:ball-complete}
A Cauchy sequence for $\omega+\omega_0$ in a component of $D\cap B_0$ is a Cauchy sequence for $\omega$ in a component of $D$, and it is a Cauchy sequence for $\omega_0$ in $B_0$.
Hence it converges to a point of $D\cap B_0$.
The components of $D\cap B_0$ are open, so the limit lies in the same component.

\ref{it:ball-connected}
The form $\omega_0$ is bounded on $B$, so $\omega+\omega_0$ has finite mass on $B\cap D$.
Suppose that $B\cap D$ is the union of two disjoint nonempty open sets.
The function that is equal to $1$ on the first and to $0$ on the second is bounded and holomorphic.
By \ref{it:ball-complete} and \cref{fact:cutoff}, it extends to a holomorphic function $f$ on $B$.
Since $f^2=f$ on a dense subset of $B$, the function $f$ is constant, a contradiction.
Hence $B\cap D$ is connected, and it lies in one component $D_1$.
This component is dense in $B$.

\ref{it:ball-polar}
Let $T$ be the sum of $\omega_0|_B$ and of the extension of $\omega|_{B\cap D}$ by zero.
It is a closed positive current on $B$ that is equal to $\omega+\omega_0$ on $B\cap D=B\cap D_1$.
By \cref{fact:pluripolar} for $\Omega=D_1$ and $O=B$, the set $B\setminus D_1=B\setminus D$ is pluripolar.
\end{proof}

\begin{lemma}\label{lem:largest}
Let $X$, $D$, $\omega$ and $G$ be as in \cref{def:largest}, and let $\dim X\ge2$.
Then $G\setminus D$ is a relatively closed, locally pluripolar subset of $G$, the set $O=G$ has properties \ref{it:def-current} and \ref{it:def-psh}, and the extension of a function in $\PSH(D)$ to $G$ is unique.
\end{lemma}

\begin{proof}
Local integrability and closedness can be tested on the members of an open cover, by a partition of unity.
Hence $G$ has property \ref{it:def-current}.
Every point of $G$ is the center of an open ball $B$ whose closure lies in $G\cap B_0$ for a coordinate ball $B_0$.
The set $D$ is dense in $B$, because $G\subset\overline D$, and the mass of $\omega$ on $B\cap D$ is finite.
By \cref{lem:ball}~\ref{it:ball-polar}, $B\setminus D$ is pluripolar.
Hence $G\setminus D$ is locally pluripolar in $G$, and in particular it has measure zero.
It is relatively closed, because $D$ is open.
Let $u\in\PSH(D)$.
Two plurisubharmonic extensions of $u$ to open subsets of $G$ agree almost everywhere on the intersection of these subsets, and hence everywhere.
The extensions to the sets $O$ of \cref{def:largest} therefore define a plurisubharmonic function on $G$, and it is the only plurisubharmonic extension of $u$ to $G$.
\end{proof}

\begin{proposition}\label{prop:locally-stein}
Let $X$, $D$, $\omega$ and $G$ be as in \cref{def:largest}.
Then $G$ is locally Stein.
\end{proposition}

The proof occupies \cref{subsec:contact,subsec:planes,subsec:end}.
We first show that the proposition implies the theorem.

\begin{proof}[Proof of \cref{thm:structure}]
We may assume that $X$ is connected, because the sets $\widehat D$ and $G$ can be formed in each connected component of $X$ separately.
If $\dim X=1$, then every open subset of $X$ is locally Stein.
Hence $\widehat D=D$, and all statements are trivial.
Let $\dim X\ge2$.
By \cref{prop:locally-stein}, $G$ is a locally Stein open set that contains $D$, so
\[
D\subset\widehat D\subset G\subset\interior\overline D .
\]
By \cref{lem:largest}, the set $G\setminus D$ is locally pluripolar in $G$, the extension of $\omega$ by zero is a closed positive current on $G$, and every function in $\PSH(D)$ extends to $G$.
These properties pass to the open subset $\widehat D$.
The extensions to $\widehat D$ are unique, because $\widehat D\setminus D$ has measure zero.

\emph{Connected components in \ref{it:str-polar}.}
Let $Y$ be a connected component of $\widehat D$.
The set $Y\cap D$ is dense in $Y$.
Suppose that it is the union of two disjoint nonempty open sets $O_1$ and $O_2$.
Their closures in $Y$ cover $Y$, so there is a point $a\in Y$ in both closures.
Let $B\subset Y$ be a coordinate ball that contains $a$.
The set $B\setminus D$ is relatively closed in $B$ and pluripolar, so $B\cap D$ is connected \cite[Chapter~I, Corollary~5.26]{Dem}.
Since $B\cap D$ meets $O_1$ and $O_2$, this is a contradiction.
Hence $Y\cap D$ is connected, and it is a connected component of $D$.

\emph{Holomorphic functions in \ref{it:str-functions}.}
Let $f$ be a holomorphic function on $D$.
The function $\lvert f\rvert^2$ extends to a plurisubharmonic function on $\widehat D$, so $f$ is locally bounded near the relatively closed, locally pluripolar set $\widehat D\setminus D$.
Hence $f$ extends to a holomorphic function on $\widehat D$ \cite[Chapter~I, Corollary~5.25]{Dem}.
\end{proof}

\subsection{A contact point}\label{subsec:contact}

We show that, if $G$ is not locally Stein, then an analytic disc in $G$ leads to a point outside $G$ with a separating function.
Let $X$, $D$, $\omega$ and $G$ be as in \cref{def:largest}.
We may assume that $X$ is connected.
If $\dim X=1$, then \cref{prop:locally-stein} holds, so let $n=\dim X\ge2$.
We suppose that $G$ is not locally Stein, and we derive a contradiction at the end of \cref{subsec:end}.
By assumption, there is a point $x\in X$ such that $G\cap V'$ is not Stein for any open neighborhood $V'$ of $x$.
In particular, $x\notin G$.
We fix a coordinate ball $B_0$ with center $x$ and write $4\rho$ for its radius.
In \cref{subsec:contact,subsec:planes,subsec:end}, we put
\[
D_0=D\cap B_0,\qquad G_0=G\cap B_0,\qquad S=B_0\setminus G,\qquad E=B_0\setminus D .
\]
The sets $S$ and $E$ are relatively closed in $B_0$, and $S\subset E$.
The set $G_0\setminus D$ is pluripolar by \cref{lem:largest}.

The next lemma produces a point of $S$ with a function that separates it from the rest of $S$ on a sphere.
The argument is that of \cite[Lemma~5.6]{A26} in the ball $B_0$.
An analytic disc in $G$ is enlarged to a tube, until the tube touches $S$ (\cref{fig:contact}).

\begin{lemma}\label{lem:contact}
Suppose that $G$ is not locally Stein, and let $B_0$ and $S$ be as above.
Then there are a point $p\in S$, an open ball $V$ with center $p$ and $\overline V\subset B_0$, and a smooth real function $q$ on a neighborhood of $\overline V$.
There are also a nonempty open set $\mathcal P$ of two-dimensional complex subspaces of $\C^n$ and a number $c>0$ such that
\begin{equation}\label{eq:contact}
q(p)>0,\qquad q<0\ \text{ on }S\cap\partial V,\qquad (dd^cq)_z|_P\ge c\,\beta|_P\quad(z\in\overline V,\ P\in\mathcal P).
\end{equation}
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.3cm,y=1.3cm,line cap=round]
  \fill[black!12] plot[domain=-3:3,samples=40] (\x,{1+0.04*(\x-0.4)^2})
    -- plot[domain=3:-3,samples=40] (\x,{-1-0.04*(\x-0.4)^2}) -- cycle;
  \draw plot[domain=-3:3,samples=40] (\x,{1+0.04*(\x-0.4)^2});
  \draw plot[domain=-3:3,samples=40] (\x,{-1-0.04*(\x-0.4)^2});
  \draw[line width=1.6pt] plot[domain=-1.9:2.8,samples=50] (\x,{1+0.24*(\x-0.4)^2});
  \draw[thick] (-3,0) -- (3,0);
  \fill (-3,0) circle (1.6pt) (3,0) circle (1.6pt);
  \fill (0.4,0) circle (1.6pt) node[below] {$\ell(\tau_0)$};
  \draw[dashed,thick] (0.4,1) circle (0.55);
  \fill (0.4,1) circle (2.4pt);
  \draw[fill=white] (-0.145,1.071) circle (2pt) (0.945,1.071) circle (2pt);
  \node[below] at (0.4,0.93) {$p$};
  \node[above] at (0.4,1.55) {$V$};
  \node[above] at (-1.9,0) {$\ell(\overline\Delta)$};
  \node at (-1.9,-0.6) {tube in $G$};
  \node[right] at (2.85,2.38) {$S$};
\end{tikzpicture}
\caption{The contact point in the proof of \cref{lem:contact} (schematic).
The shaded tube around the disc $\ell(\overline\Delta)$ lies in $G$ and touches $S$ (thick curve) at $p$.
The function $q$ is positive at $p$ and negative at the points of $S\cap\partial V$ (white).}
\label{fig:contact}
\end{figure}

\begin{proof}
\emph{The disc.}
For $z\in G_0$, let $\delta(z)$ be the Euclidean distance from $z$ to $\C^n\setminus G_0$.
Let $z\in G_0$ with $\lvert z-x\rvert<\rho$.
Then $\delta(z)\le\lvert z-x\rvert<\rho$, because $x\notin G$.
Hence every point of $\C^n\setminus G_0$ nearest to $z$ lies in the ball of radius $2\rho$ about $x$, and therefore in $S$.

The function $-\log\delta$ is not plurisubharmonic on $\{z\in G_0:\lvert z-x\rvert<\rho\}$.
Otherwise the maximum of $-\log\delta$ and $(\rho^2-\lvert z-x\rvert^2)^{-1}$ would be a continuous plurisubharmonic exhaustion function of this open subset of $\C^n$, which would then be Stein, contrary to the choice of $x$.
Hence there are $z_0\in G_0$ and $w\in\C^n\setminus\{0\}$ such that the map $\ell(\tau)=z_0+\tau w$ sends the closed unit disc $\overline\Delta$ into $\{z\in G_0:\lvert z-x\rvert<\rho\}$, and $-\log\delta(z_0)$ is greater than the mean of $-\log\delta\circ\ell$ over $\partial\Delta$.
We approximate $-\log\delta\circ\ell$ on $\partial\Delta$ uniformly from strictly above by a trigonometric polynomial.
This gives a holomorphic polynomial $g$ with
\begin{equation}\label{eq:disc-boundary}
-\log\delta(\ell(\tau))<\operatorname{Re}g(\tau)\quad(\lvert\tau\rvert=1),\qquad\operatorname{Re}g(0)<-\log\delta(z_0).
\end{equation}

\emph{The contact point.}
Choose $\varepsilon>0$ with $\varepsilon<-\log\delta(z_0)-\operatorname{Re}g(0)$, and put
\[
\eta(\tau)=-\log\delta(\ell(\tau))-\operatorname{Re}g(\tau)+\varepsilon\lvert\tau\rvert^2\qquad(\lvert\tau\rvert\le1).
\]
By \eqref{eq:disc-boundary}, $\eta<\varepsilon$ on $\partial\Delta$, and $\eta(0)>\varepsilon$.
Hence $\eta$ attains its maximum at a point $\tau_0$ with $\lvert\tau_0\rvert<1$.
Let $p$ be a point of $\C^n\setminus G_0$ nearest to $\ell(\tau_0)$, and put $w'=p-\ell(\tau_0)\ne0$.
Then $p\in S$, because $\lvert\ell(\tau_0)-x\rvert<\rho$.

\emph{Independence of $w$ and $w'$.}
Suppose that $w'$ is a complex multiple of $w$.
Then $p=\ell(\tau_1)$ for some $\tau_1\in\C$, and $\lvert\tau_1\rvert>1$ because $\ell(\overline\Delta)\subset G$.
The function $-\log\lvert p-\ell(\tau)\rvert-\operatorname{Re}g(\tau)+\varepsilon\lvert\tau\rvert^2$ is then strictly subharmonic near $\overline\Delta$.
Since $p\notin G_0$, it is at most $\eta(\tau)\le\eta(\tau_0)$ on $\overline\Delta$, with equality at $\tau_0$.
This contradicts the maximum principle.
Hence $w$ and $w'$ are linearly independent over $\C$, and their complex span $P_0$ has dimension two.

\emph{A function that describes the contact.}
Let $\mu$ be a complex affine function on $\C^n$ with $\mu(\ell(\tau)+\zeta w')=\tau$ for all $\tau,\zeta\in\C$.
Near $p$, put
\[
\sigma(z)=-\log\lvert z-\ell(\mu(z))\rvert-\operatorname{Re}g(\mu(z))+\varepsilon\lvert\mu(z)\rvert^2-\eta(\tau_0) .
\]
This function is smooth near $p$, and $\sigma(p)=0$.
If $z\in S$ is close to $p$, then $\lvert\mu(z)\rvert<1$ and $\lvert z-\ell(\mu(z))\rvert\ge\delta(\ell(\mu(z)))$, so
\begin{equation}\label{eq:sigma-on-S}
\sigma(z)\le\eta(\mu(z))-\eta(\tau_0)\le0 .
\end{equation}
In the coordinates $(\tau,\zeta)\mapsto\ell(\tau)+\zeta w'$ of the plane $p+P_0$, in which $p=(\tau_0,1)$, we have
\[
\sigma=-\log\lvert\zeta\rvert-\log\lvert w'\rvert-\operatorname{Re}g(\tau)+\varepsilon\lvert\tau\rvert^2-\eta(\tau_0) .
\]
Hence, at $p$,
\[
dd^c(\sigma+\sigma^2)|_{P_0}=\varepsilon\,i\,d\tau\wedge d\bar\tau+2i\,\partial\sigma\wedge\bar\partial\sigma|_{P_0} .
\]
This form is positive definite, because the coefficient of $d\zeta$ in $\partial\sigma$ is $-\frac12$ at $p$.

\emph{The ball $V$ and the function $q$.}
By continuity, there are a number $c>0$, an open neighborhood $\mathcal P$ of $P_0$ in the Grassmannian and a radius $r>0$ such that the following holds for the ball $V$ with center $p$ and radius $r$.
We have $\overline V\subset B_0$, the function $\sigma$ is smooth with $\lvert\sigma\rvert\le1$ near $\overline V$, the inequality \eqref{eq:sigma-on-S} holds on $S\cap\overline V$, and $dd^c(\sigma+\sigma^2)_z|_P\ge2c\,\beta|_P$ for $z\in\overline V$ and $P\in\mathcal P$.
Put
\[
q(z)=\sigma(z)+\sigma(z)^2-c\,\lvert z-p\rvert^2+\tfrac12cr^2 .
\]
Then $(dd^cq)_z|_P\ge c\,\beta|_P$ for $z\in\overline V$ and $P\in\mathcal P$, and $q(p)=\frac12cr^2>0$.
On $S\cap\partial V$, we have $-1\le\sigma\le0$, so $q\le-\frac12cr^2<0$.
\end{proof}

\subsection{Estimates on two-planes}\label{subsec:planes}

We bound the mass of closed positive currents near the contact point on almost every two-plane.
We keep the notation of \cref{subsec:contact}, and we fix $p$, $V$, $q$, $\mathcal P$ and $c$ as in \cref{lem:contact}.
For a set $Z\subset\C^n$ and a two-plane $L$, we write $Z_L=Z\cap L$, and $dV_L$ is the Lebesgue measure of $L$.
Forms and functions are restricted to $L$, and $\beta|_L$ is the standard K\"ahler form of $L$.

\begin{lemma}\label{lem:planes}
Let $p$, $V$, $q$, $\mathcal P$ and $c$ be as in \cref{lem:contact}, and let $P\in\mathcal P$.
For almost every $y\in P^\perp$, the plane $L=y+P$ has the property that $E_L\cap V\cap\{q>0\}$ is pluripolar in $L$.
The set $E\cap V\cap\{q>0\}$ has measure zero.
\end{lemma}

\begin{proof}
On $\partial V$, the function $q$ is negative at the points of $S$, but it can be positive at points of $G_0\setminus D$.
We therefore add to $q$ a small multiple of a function with poles on $G_0\setminus D$, and we apply \cref{fact:localization} to the sum on $L$.

Let $v\in\PSH(\C^n)$ be a function with $v\not\equiv-\infty$, with $v=-\infty$ on $G_0\setminus D$ and with $v\le-1$ on $\overline V$.
By Fubini's theorem, $v_L=v|_L$ is not identically $-\infty$ for almost every $y$.
Fix such a plane $L$.
If $L$ does not meet $V$, then there is nothing to prove, so we assume that it does.

Let $j\ge1$ be an integer.
On the compact set $E_L\cap\partial V$ we have $q+v_L/j<0$, because $q<0$ and $v_L<0$ at its points in $S$, and $v_L=-\infty$ at its points in $G_0\setminus D$.
By compactness, one of the regularizations of $v_L$, denoted by $v_j$, satisfies $q+v_j/j<0$ on $E_L\cap\partial V$.
The function $q_j=q|_L+v_j/j$ is smooth and plurisubharmonic near $\overline V\cap L$.

We claim that $E_L\cap V\cap\{q_j>0\}$ is pluripolar in $L$.
If $D\cap B_0\cap L=\varnothing$, then $q_j<0$ on $\partial V\cap L$, and the set is empty by the maximum principle.
Otherwise let $\omega_0$ be a complete K\"ahler form on $B_0$.
A connected component of $D_0\cap L$ is a closed submanifold of $D_0$, so the restriction of $\omega+\omega_0$ to it is complete by \cref{lem:ball}~\ref{it:ball-complete}.
The claim follows from \cref{fact:localization} for $W=B_0\cap L$, $A=E_L$, the ball $V\cap L$ and the function $q_j$.

A point of $E_L\cap V$ with $q>0$ and $v_L>-\infty$ satisfies $q_j\ge q+v_L/j>0$ for all large $j$.
Hence $E_L\cap V\cap\{q>0\}$ is contained in the union of $\{v_L=-\infty\}$ and of countably many pluripolar sets.
Pluripolar sets have measure zero, so $E\cap V\cap\{q>0\}$ has measure zero by Fubini's theorem.
\end{proof}

\begin{lemma}\label{lem:plane-estimates}
Let $p$, $V$, $q$, $\mathcal P$ and $c$ be as in \cref{lem:contact}.
Then there are an open ball $N$ with center $p$ and $\overline N\subset V\cap\{q>0\}$, a compact set $F_0\subset G_0$ and a constant $C_0$ such that, for every $P\in\mathcal P$ and almost every $y\in P^\perp$, the plane $L=y+P$ has the following two properties.
\begin{enumerate}
\item\label{it:plane-mass} Let $T$ be a closed positive $(1,1)$-current on $(D_0)_L$, and let $b\ge0$ be a measurable function on $(D_0)_L$ with $b\,dV_L\le T\wedge\beta|_L$. Then
\begin{equation}\label{eq:plane-estimate}
\int_{N\cap D_L}b\,dV_L\le C_0\int_{F_0\cap D_L}T\wedge\beta|_L .
\end{equation}
\item\label{it:plane-closed} Let $T$ be a smooth closed positive $(1,1)$-form on $N\cap D_L$ with $\int_{N\cap D_L}T\wedge\beta|_L<\infty$. Then the extension of $T$ by zero is a closed current on $N_L$.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof is that of \cite[Lemma~6.1]{A26}, with the ball $B_0$ in place of $\interior\overline D$.
Its idea is to apply Stokes' theorem to a convex function of $q$, so that the mass near $p$ is bounded by the mass on a compact subset of $G$.
Since $T$ is defined on $D_L$ only, the test functions must vanish near $E_L$, and for this we use functions with poles on a part of $E_L$.

\emph{Choice of $N$ and $F_0$.}
Put $s=\frac13q(p)>0$.
The set $S\cap\overline V\cap\{q\ge s\}$ is compact and does not meet $\partial V$.
Let $\theta\in C_c^\infty(V)$ be a function with $0\le\theta\le1$ that is equal to $1$ on a neighborhood of this set.
Then $F_0=\operatorname{supp}d\theta\cap\{q\ge s\}$ is a compact subset of $V\setminus S$, and hence of $G_0$ (see \cite[Figure~1]{A26}).
Since $p\in S$ and $q(p)=3s$, there is an open ball $N$ with center $p$ and $\overline N\subset V$ such that $\theta=1$ and $q\ge2s$ on $\overline N$.

\emph{Functions with poles.}
Let $P\in\mathcal P$.
We show both properties for every plane $L=y+P$ such that $E_L\cap V\cap\{q>0\}$ is pluripolar in $L$.
By \cref{lem:planes}, this is the case for almost every $y$.
We may assume that $L$ meets $N$.
There is a function $v\in\PSH(L)$ with $v\not\equiv-\infty$ that is equal to $-\infty$ on this set and satisfies $v<0$ on $\overline V\cap L$.
Put $C_q=\sup_{\overline V}\lvert q\rvert$.
The compact set $E_L\cap\operatorname{supp}\theta\cap\{q\ge s\}$ is contained in $\{v=-\infty\}$.
Hence a subsequence $v_j$, $j\ge1$, of the regularizations of $v$ satisfies $v\le v_j<0$ on $\overline V\cap L$ and
\begin{equation}\label{eq:plane-poles}
v_j<-j(1+C_q)\quad\text{on a neighborhood of }E_L\cap\operatorname{supp}\theta\cap\{q\ge s\} .
\end{equation}
In particular, $v_j/j\to0$ almost everywhere on $V\cap L$.
Put $\gamma(t)=\max(t,0)^3$ for $t\in\R$.
This function is convex, nondecreasing and of class $C^2$.

\emph{Proof of \ref{it:plane-mass}.}
Put $s_j=q-s+v_j/j$ and $w_j=\gamma(s_j)$.
On $V\cap L$, we have $0\le w_j\le C_q^3$ and $dd^cw_j\ge\gamma'(s_j)\,dd^cs_j\ge c\,\gamma'(s_j)\,\beta|_L$.
The function $w_j$ vanishes near $E_L\cap\operatorname{supp}\theta$.
Indeed, near points with $q\ge s$ we have $s_j<q-s-1-C_q<0$ by \eqref{eq:plane-poles}, and near points with $q<s$ we have $s_j\le q-s<0$.
Hence $\operatorname{supp}\theta\cap\operatorname{supp}w_j\cap L$ is a compact subset of $V\cap D_L$.
Let $C_\theta$ be a constant with $dd^c\theta\le C_\theta\beta$.
Since $w_j=0$ where $q\le s$, equation \eqref{eq:plane-stokes} on $W=V\cap D_L$ gives
\[
\int_{V\cap D_L}\theta\,dd^cw_j\wedge T=\int_{V\cap D_L}w_j\,dd^c\theta\wedge T\le C_q^3C_\theta\int_{F_0\cap D_L}T\wedge\beta|_L .
\]
The left side is at least $c\int_{N\cap D_L}\gamma'(s_j)\,b\,dV_L$, because $\theta=1$ on $N$.
Almost everywhere on $N_L$, the limit of $\gamma'(s_j)$ is $3(q-s)^2\ge3s^2$.
Fatou's lemma gives \eqref{eq:plane-estimate} with $C_0=C_q^3C_\theta/(3cs^2)$, which does not depend on $P$ and $y$.

\emph{Proof of \ref{it:plane-closed}.}
On $\overline N$, we have $\theta=1$ and $q\ge2s$, so $v_j<-j$ near $E_L\cap\overline N$ by \eqref{eq:plane-poles}.
The functions $\zeta_j=\gamma(1+v_j/j)$ are plurisubharmonic of class $C^2$ on $N_L$ with values in $[0,1]$, they vanish near $E_L\cap\overline N$, and they tend to $1$ almost everywhere.
We have to show that $\int_{N\cap D_L}d\alpha\wedge T=0$ for every smooth real one-form $\alpha$ with compact support in $N_L$.
We may assume that $\alpha=\xi\,d^c\lambda$ with a real function $\xi\in C_c^\infty(N_L)$ and a real linear function $\lambda$ on $L$, because these forms span.
The form $(1-(1-\zeta_j)^2)\alpha$ has compact support in $N\cap D_L$, so
\[
\int_{N\cap D_L}\bigl(1-(1-\zeta_j)^2\bigr)\,d\alpha\wedge T=-2\int_{N\cap D_L}(1-\zeta_j)\,\xi\,d\zeta_j\wedge d^c\lambda\wedge T .
\]
By the Cauchy--Schwarz inequality, the square of the right side is at most $4I_jJ_j$ with
\[
I_j=\int_{N\cap D_L}\xi^2\,d\zeta_j\wedge d^c\zeta_j\wedge T,\qquad J_j=\int_{N\cap D_L}(1-\zeta_j)^2\,d\lambda\wedge d^c\lambda\wedge T .
\]
Since $2\,d\zeta_j\wedge d^c\zeta_j\le dd^c(\zeta_j^2)$, the integral $I_j$ is by \eqref{eq:plane-stokes} at most
\[
\tfrac12\int_{N\cap D_L}\zeta_j^2\,dd^c(\xi^2)\wedge T\le C_\xi\int_{N\cap D_L}T\wedge\beta|_L
\]
with a constant $C_\xi$ that depends only on $\xi$.
The integral $J_j$ tends to $0$ by dominated convergence, because the measure $T\wedge\beta|_L$ is finite and absolutely continuous.
For the same reason, the left side of the equation tends to $\int_{N\cap D_L}d\alpha\wedge T$.
\end{proof}

\subsection{End of the proof}\label{subsec:end}

Let $N$, $F_0$ and $C_0$ be as in \cref{lem:plane-estimates}.
We show that a ball about $p$ has properties \ref{it:def-current} and \ref{it:def-psh} of \cref{def:largest}, although $p\notin G$.
The estimates bound masses near $p$ by masses on the compact subset $F_0$ of $G$, where they are finite by \cref{lem:largest}.

\begin{proof}[Proof of \cref{prop:locally-stein}]
By \cref{lem:planes}, the set $N\setminus D$ has measure zero.
Hence $D$ is dense in $N$, and $N\subset\interior\overline D$.

\emph{Finite mass.}
Let $P\in\mathcal P$.
We apply \cref{lem:plane-estimates}~\ref{it:plane-mass} to $T=\omega|_{D_L}$ and $b\,dV_L=T\wedge\beta|_L$, and we integrate over $y$ by \eqref{eq:slicing}.
This gives
\[
\int_{N\cap D}\omega\wedge\beta\wedge\sigma_P\le C_0\int_{F_0\cap D}\omega\wedge\beta\wedge\sigma_P<\infty .
\]
The right side is finite, because $F_0$ is a compact subset of $G$ and $G$ has property \ref{it:def-current}.
We sum over the finite set $\mathcal P'$ of \eqref{eq:finite-directions} and obtain $\int_{N\cap D}\omega\wedge\beta^{n-1}<\infty$.
Let $\widetilde\omega$ be the extension of $\omega|_{N\cap D}$ by zero to $N$.

\emph{Closedness.}
Let $\alpha$ be a smooth one-form with compact support in $N$, and let $P\in\mathcal P$.
For almost every $y$, the mass of $\omega$ on $N\cap D_L$ is finite, so $\int_{N\cap D_L}d\alpha\wedge\omega=0$ by \cref{lem:plane-estimates}~\ref{it:plane-closed}.
Hence $\int_Nd\alpha\wedge\widetilde\omega\wedge\sigma_P=0$ by \eqref{eq:slicing}.
For $n=2$, this shows that $\widetilde\omega$ is closed.
Let $n\ge3$.
For constant $(1,0)$-forms $\tau_1,\dots,\tau_{n-2}$, the number
\[
\int_Nd\alpha\wedge\widetilde\omega\wedge i\tau_1\wedge\bar\tau_1\wedge\dots\wedge i\tau_{n-2}\wedge\bar\tau_{n-2}
\]
is a polynomial in the real and imaginary parts of the coefficients of the forms $\tau_j$.
It vanishes if the forms $\tau_j$ are linearly independent and their common kernel is in $\mathcal P$, because then the product of the forms $i\tau_j\wedge\bar\tau_j$ is a multiple of $\sigma_P$.
These tuples form a nonempty open set, so the polynomial is zero.
The products $i\tau_1\wedge\bar\tau_1\wedge\dots\wedge i\tau_{n-2}\wedge\bar\tau_{n-2}$ span the constant $(n-2,n-2)$-forms \cite[Chapter~III, Lemma~1.4]{Dem}.
To test the closedness of $\widetilde\omega$, it suffices to use finite sums of products of a one-form $\alpha$ as above and a constant $(n-2,n-2)$-form, for reasons of bidegree.
Hence $\widetilde\omega$ is closed on $N$.

\emph{Pluripolarity.}
Let $\omega_0$ be a complete K\"ahler form on $B_0$.
By \cref{lem:ball}, applied to the ball $B=N$, there is a connected component $D_1$ of $D_0$ with $N\cap D=N\cap D_1$ and $N\subset\interior\overline{D_1}$, and $N\setminus D$ is pluripolar.

\emph{Plurisubharmonic functions.}
Let $u\in\PSH(D)$, and let $u_G$ be its plurisubharmonic extension to $G$, which exists by \cref{lem:largest}.
Put $a=\max(u,0)$ on $D$ and $a_G=\max(u_G,0)$ on $G$.
These functions and their squares are plurisubharmonic and locally bounded.
Let $P\in\mathcal P$, and let $L=y+P$ be a plane as in \cref{lem:plane-estimates}.
Let $a_L$ be the restriction of $a$ to $(D_0)_L$.
By \cref{fact:energy}~\ref{it:energy-inequality}, we can apply \cref{lem:plane-estimates}~\ref{it:plane-mass} to $T=dd^c(a_L^2)$ and to the function $b$ with $b\,dV_L=2\,da_L\wedge d^ca_L\wedge\beta|_L$.
Let $\chi\in C_c^\infty(G_0)$ be a function with $\chi\ge0$ and $\chi=1$ on $F_0$.
The current $dd^c(a_G^2|_L)$ on $G_0\cap L$ is positive and equal to $T$ on $(D_0)_L$, so
\[
\int_{F_0\cap D_L}T\wedge\beta|_L\le\int_{G_0\cap L}\chi\,dd^c(a_G^2|_L)\wedge\beta|_L=\int_{G_0\cap L}a_G^2\,dd^c(\chi|_L)\wedge\beta|_L\le C_u .
\]
The constant $C_u$ does not depend on $P$ and $y$, because $a_G$ is bounded on the compact set $\operatorname{supp}\chi$.
Hence $\int_{N\cap D_L}da_L\wedge d^ca_L\wedge\beta|_L\le\frac12C_0C_u$.

By \cref{fact:energy}~\ref{it:energy-inequality}, $a\in W^{1,2}_{\mathrm{loc}}(D_0)$, and for almost every $y$ the weak differential of $a_L$ is the restriction of $da$ to $L$, as one sees by approximation with smooth functions.
The planes that meet $N$ correspond to a bounded set of $y$.
We integrate over this set by \eqref{eq:slicing}, sum over $P\in\mathcal P'$ and use \eqref{eq:finite-directions} for $\mu=da\wedge d^ca$ at each point.
By \eqref{eq:gradient-trace}, we obtain $\int_{N\cap D}\lvert\nabla a\rvert^2\,dV<\infty$.

Let $N'$ be a smaller open ball with center $p$ and $\overline{N'}\subset N$.
The form $\omega+\omega_0$ is complete on the bounded domain $D_1$ and has finite mass on $N'\cap D_1$.
Moreover, $\overline{N'}\subset\interior\overline{D_1}$, and $N'\setminus D_1$ is pluripolar.
By \cref{fact:energy}~\ref{it:energy-extension} for $\Omega=D_1$, the restriction of $u$ to $N'\cap D$ extends to a plurisubharmonic function on $N'$.
This includes the case in which $u$ is $-\infty$ on $D_1$, where the extension is $-\infty$.

\emph{Conclusion.}
The open set $N'\subset\interior\overline D$ has properties \ref{it:def-current} and \ref{it:def-psh}.
Hence $p\in N'\subset G$, which contradicts $p\in S$.
So $G$ is locally Stein.
\end{proof}
\section{Further properties of $\widehat D$}\label{sec:comparison}

We give a criterion for $\widehat D=X$, compare $\widehat D$ with the open set $G$ of the proof, and show that $L^2$ extension theorems pass from $\widehat D$ to $D$.

\subsection{The sets $\widehat D$ and $G$}\label{subsec:sets}

The first lemma is a criterion for $\widehat D=X$, and the set $G$ is that of \cref{def:largest}.

\begin{lemma}\label{lem:small}
Let $X$ be a complex manifold of dimension $n\ge2$, and let $D\subset X$ be an open set such that $X\setminus D$ has $(2n-2)$-dimensional Hausdorff measure zero.
Then $\widehat D=X$.
\end{lemma}

\begin{proof}
Let $B\subset X$ be a coordinate ball.
By \cref{lem:hull}~\ref{it:hull-test}, $B\cap\widehat D$ is Stein, so it has a plurisubharmonic exhaustion function $\varphi$.
The set $B\setminus\widehat D$ is relatively closed in $B$ and has $(2n-2)$-dimensional Hausdorff measure zero.
By a theorem of Shiffman \cite[Theorem~3~(ii)]{Sh72}, $\varphi$ extends to a plurisubharmonic function on $B$.
This function is locally bounded above.
Suppose that there is a point $a\in B\setminus\widehat D$.
Since $\widehat D$ is dense in $B$, there are points of $B\cap\widehat D$ that tend to $a$, and $\varphi$ tends to $+\infty$ along them, a contradiction.
Hence $B\subset\widehat D$.
\end{proof}

\begin{proposition}\label{prop:equal}
Let $X$, $D$, $\omega$ and $G$ be as in \cref{def:largest}.
If $\widehat D$ is Stein, then $G=\widehat D$.
\end{proposition}

\begin{proof}
We have $\widehat D\subset G$ by \cref{prop:locally-stein}.
Suppose that $G\ne\widehat D$.
Since $\widehat D$ is dense in $G$, there is a point $a\in G\cap\partial\widehat D$.
Let $\varphi$ be a plurisubharmonic exhaustion function of $\widehat D$.
If $\widehat D$ has infinitely many connected components $Y_1,Y_2,\dots$, we choose $\varphi\ge i$ on $Y_i$.
By \cref{def:largest}, the restriction of $\varphi$ to $D$ extends to a plurisubharmonic function on an open neighborhood of $a$ in $G$, and this function is bounded above near $a$.
But there are points of $D$ that tend to $a$, and $\varphi$ tends to $+\infty$ along them, a contradiction.
\end{proof}

In general, $G$ can be larger than $\widehat D$.

\begin{example}\label{ex:blow-up}
Let $\pi\colon X\to\mathbb P^2$ be the blow-up of a point $o$, let $C=\pi^{-1}(o)$, and let $D=X\setminus C$.
Since $C$ is a complex hypersurface, $D$ is locally Stein, so $\widehat D=D$.
We construct a complete K\"ahler form on $D$ for which $G=X$.

Let $z$ be an affine coordinate centered at $o$, and put $t=\log\lvert z\rvert^2$ and $\phi=-\log(-t)$ near $o$.
Then
\begin{equation}\label{eq:loglog}
dd^c\phi=\frac{dd^ct}{-t}+\frac{dt\wedge d^ct}{t^2}\ge d\phi\wedge d^c\phi .
\end{equation}
Let $\chi$ be a cutoff function that is $1$ near $o$, and let $\omega_{FS}$ be the Fubini--Study form.
For large $M$, the form $\omega=M\omega_{FS}+dd^c(\chi\phi)$ is a K\"ahler form on $\mathbb P^2\setminus\{o\}$.
It is complete, because $\phi\to-\infty$ at $o$ and $\omega\ge d\phi\wedge d^c\phi$ near $o$.
We regard it as a form on $D$.

The function $\phi\circ\pi$ is plurisubharmonic near $C$.
Its pole along $C$ is weaker than logarithmic, so its Lelong numbers on $C$ are $0$, and $dd^c(\phi\circ\pi)$ has no mass on $C$ by \cite[Chapter~III, Proposition~8.16]{Dem}.
Hence the extension of $\omega$ by zero to $X$ is closed.
Every plurisubharmonic function on $D\cong\mathbb P^2\setminus\{o\}$ extends to $\mathbb P^2$ by \cite[Theorem~3~(ii)]{Sh72}, and is therefore constant.
So $X$ has properties \ref{it:def-current} and \ref{it:def-psh} of \cref{def:largest}, and $G=X\ne\widehat D$.
\end{example}

\begin{remark}\label{rem:stein}
If $X$ is a Stein manifold, then \cref{thm:structure} can be reduced to the case $X=\C^m$.
Embed $X$ as a closed submanifold of $\C^m$, and take a holomorphic retraction $\pi$ of a pseudoconvex neighborhood $W$ of $X$ onto $X$ \cite[Main Theorem and Corollary~1]{Siu76}.
Then apply \cref{thm:structure} to $\pi^{-1}(D)\subset\C^m$ with the sum of $\pi^*\omega$ and a complete K\"ahler form of $W$.
Let $\Omega'$ be the smallest Stein open subset of $\C^m$ that contains $\pi^{-1}(D)$.
Then $\Omega'\cap X=\widehat D$, because $\pi^{-1}(\widehat D)$ and $\Omega'\cap X$ are Stein.
Near $X$, there are local coordinates $(x,y)$ with $\pi(x,y)=x$, and the conclusions for $D$ follow by restriction to the slices $\{y=y_0\}$ for almost every $y_0$.
This applies in two more situations.
\begin{enumerate}
\item\label{it:rem-hull} If $\widehat D$ is Stein, one can replace $X$ by $\widehat D$.
\item\label{it:rem-neighborhood} Let $\widehat D=X$, and suppose that $X\setminus D$ has a Stein open neighborhood $U$. Let $U'$ be the smallest Stein open subset of $U$ that contains $D\cap U$. Then $D\cup U'$ is locally Stein in $X$, because it is equal to $U'$ in $U$ and to $X$ near the points of $X\setminus U$. Hence $D\cup U'=X$ and $U'=U$. The sum of $\omega$ and a complete K\"ahler form of $U$ is complete on $D\cap U$, and \cref{thm:structure}, applied to this sum in the Stein manifold $U$, shows that $\widetilde\omega$ is closed.
\end{enumerate}
\end{remark}

The following example shows that $\widehat D$ cannot be constructed in small balls.

\begin{example}\label{ex:local}
The construction of Levenberg, Martin and Poletsky \cite[Proposition~2.15~(B) and Examples~2.17]{LMP92} with sufficiently fast increasing exponents gives a holomorphic function $f$ on the unit disc $\Delta$, continuous on $\overline\Delta$, such that the closed graph
\[
\Gamma=\{(z,f(z)):z\in\overline\Delta\}
\]
is the set $\{u=-\infty\}$ of a plurisubharmonic function $u$ on $\C^2$.
By a theorem of Wang \cite[Theorem~5.1]{Wan23}, the set $D=\C^2\setminus\Gamma$ has a complete K\"ahler metric.
Since $\Gamma$ is compact and pluripolar, $D$ is connected \cite[Chapter~I, Corollary~5.26]{Dem}, and every holomorphic function on $D$ extends to $\C^2$ by Hartogs' theorem.
Hence the Stein open set $\widehat D$ is equal to $\C^2$.

Let $a\in\Gamma$ be a point over $\Delta$, and let $B$ be a small ball with center $a$.
Then $\Gamma\cap B$ is a complex hypersurface of $B$, so $D\cap B$ is Stein.
Hence the smallest Stein open subset of $B$ that contains $D\cap B$ is $D\cap B$ itself, whereas $\widehat D\cap B=B$.

For an open ball $B$, let $D_B$ be the smallest Stein open subset of $B$ that contains $D\cap B$.
There is no open set $W\subset\C^2$ with $W\cap B=D_B$ for all sufficiently small balls $B$ about every point of $\C^2$.
Such a set would be locally Stein and contain $D$, so it would be equal to $\C^2$, but $D_B\ne B$ for the balls above.
\end{example}

\subsection{Transfer of $L^2$ extension theorems}\label{subsec:l2}

An $L^2$ extension theorem on $\widehat D$ gives an $L^2$ extension theorem on $D$ with the same constant.
For bounded domains and affine subspaces in $\C^n$, we proved this in \cite[Lemma~7.1 and Remark~7.2]{A26}, and the argument does not use that $\widehat D$ is Stein.
In the opposite direction, Ohsawa \cite[Theorem~4]{Oh01} obtained an extension theorem on manifolds from a Stein open subset whose complement is negligible for $L^2$ holomorphic functions.

\begin{proposition}\label{prop:l2}
Let $X$ be a complex manifold and $D\subset X$ an open set that has a complete K\"ahler form.
Let $H$ be a closed complex submanifold of $\widehat D$, and let $\mu$ and $\mu_H$ be measures with continuous positive densities on $\widehat D$ and $H$.
Let $L$ be a holomorphic line bundle on $\widehat D$ with a smooth Hermitian metric $\lvert\cdot\rvert$, let $\varphi\in\PSH(D)$, and let $\widehat\varphi\in\PSH(\widehat D)$ be its extension.
\begin{enumerate}
\item\label{it:l2-continuation} Let $f$ be a holomorphic section of $L$ on $D\cap H$ with $\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,d\mu_H<\infty$. Then there is a holomorphic section $\widehat f$ of $L$ on $H$ with $\widehat f=f$ on $D\cap H$ and
\[
\int_H\lvert\widehat f\rvert^2e^{-\widehat\varphi}\,d\mu_H=\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,d\mu_H .
\]
\item\label{it:l2-transfer} Let $C>0$ be a constant such that every holomorphic section $g$ of $L$ on $H$ with $\int_H\lvert g\rvert^2e^{-\widehat\varphi}\,d\mu_H<\infty$ is the restriction of a holomorphic section $F$ of $L$ on $\widehat D$ with
\[
\int_{\widehat D}\lvert F\rvert^2e^{-\widehat\varphi}\,d\mu\le C\int_H\lvert g\rvert^2e^{-\widehat\varphi}\,d\mu_H .
\]
Then the same holds with $D$, $D\cap H$ and $\varphi$ in place of $\widehat D$, $H$ and $\widehat\varphi$.
\end{enumerate}
\end{proposition}

Here, $\lvert f\rvert^2e^{-\varphi}$ is read as $0$ where $f=0$ and $\varphi=-\infty$.

\begin{proof}
\ref{it:l2-continuation}
We may assume that $X$ is connected.
If $\dim X=1$, then $\widehat D=D$, and there is nothing to prove, so let $\dim X\ge2$.
We may also assume that $H$ is connected and meets $D$, because we can put $\widehat f=0$ on the components of $H$ that do not meet $D$.
If $H$ is a point, there is nothing to prove, so let $k=\dim H\ge1$.
Let $\omega$ be a complete K\"ahler form on $D$, and let $Y$ be the closure of $D\cap H$ in $H$.
The idea is that $\omega|_{D\cap H}$ has finite mass near every point of $Y$, so that \cref{fact:cutoff} applies in $H$.

Let $x\in Y$.
Choose a coordinate ball $B_0\subset\widehat D$ with center $x$ in which $H$ is a complex linear subspace, over which $L$ is trivial, and on which $\widetilde\omega=dd^c\psi$ with a plurisubharmonic function $\psi$.
Since $\widetilde\omega=\omega$ is smooth on $D\cap B_0$, the function $\psi$ is smooth there.
Hence $\psi|_{H\cap B_0}$ is finite on the nonempty set $D\cap H\cap B_0$, and it is a plurisubharmonic function that is not identically $-\infty$.
The current $dd^c(\psi|_{H\cap B_0})$ is equal to $\omega|_H$ on $D\cap H\cap B_0$.
Let $B$ be a smaller concentric ball.
Then $\omega|_H$ has finite mass on $D\cap H\cap B$.

Let $\omega_0$ be a complete K\"ahler form on $B_0$.
By \cref{lem:ball}~\ref{it:ball-complete}, $\omega+\omega_0$ is complete on each connected component of $D\cap B_0$, and its restriction to $D\cap H\cap B_0$ is complete on each connected component, because $D\cap H\cap B_0$ is a closed submanifold of $D\cap B_0$.
We apply \cref{fact:cutoff} to $\Omega=D\cap H\cap B_0$ and to the ball $H\cap B$ in $H\cap B_0\subset\C^k$.
It shows that $(H\cap B)\setminus D$ has measure zero in $H$.
In particular, $H\cap B\subset Y$.
Hence $Y$ is open and closed in $H$, so $Y=H$, and $H\setminus D$ has measure zero in $H$.
Since $\widehat\varphi$ is bounded above on $B$, the section $f$ is in $L^2(D\cap H\cap B)$, and by \cref{fact:cutoff} it extends holomorphically to $H\cap B$.
These extensions agree on overlaps, because $D\cap H$ is dense in $H$, and they define $\widehat f$.
The equality of the integrals holds because $H\setminus D$ has measure zero.

\ref{it:l2-transfer}
Let $f$ be a holomorphic section of $L$ on $D\cap H$ with finite integral, and let $\widehat f$ be as in \ref{it:l2-continuation}.
Let $F$ be the section on $\widehat D$ given by the hypothesis for $g=\widehat f$.
Its restriction to $D$ extends $f$, and it satisfies the estimate, because $D\subset\widehat D$ and $\widehat\varphi=\varphi$ on $D$.
\end{proof}
\section{Compact manifolds}\label{sec:compact}

We prove \cref{thm:classes} and show by examples that its hypothesis on analytic subsets is needed.
Let $X$ be a compact connected complex manifold of dimension $n$, and fix a Hermitian form $h$ on $X$.

Every closed positive $(1,1)$-current $T$ on $X$ can be written as $T=\theta+dd^c\psi$ with a smooth closed real $(1,1)$-form $\theta$ and a function $\psi$ that is locally the sum of a plurisubharmonic function and a smooth function.
The class $[T]$ of $\theta$ in $H^{1,1}_{BC}(X,\R)$ does not depend on the choice of $\theta$ and $\psi$.
A class is \emph{nef} if it contains, for every $\varepsilon>0$, a smooth form $\vartheta_\varepsilon\ge-\varepsilon h$.
For a class $\alpha$ and an irreducible compact analytic subset $Y\subset X$ of dimension $k$, we write $\int_Y\alpha^k$ for the integral of the $k$-th power of a smooth representative over the regular part of $Y$.

\subsection{Statements on classes of currents}\label{subsec:currents}

We use the following theorems.
A function $\psi$ as above has \emph{analytic singularities} if locally there are finitely many holomorphic functions $f_l$, a number $c\ge0$ and a smooth function $\psi_0$ such that $\psi=c\log\sum_l\lvert f_l\rvert^2+\psi_0$.

\begin{lemma}[Demailly; see {\cite[Theorem~2.6]{Bou02}}]\label{fact:regularization}
Let $T=\theta+dd^c\psi$ be a closed positive $(1,1)$-current on $X$, and let $\gamma$ be a continuous real $(1,1)$-form with $T\ge\gamma$.
Then there are functions $\psi_j$ with analytic singularities that decrease pointwise to $\psi$ and satisfy $\theta+dd^c\psi_j\ge\gamma-\varepsilon_jh$ with $\varepsilon_j\to0$.
\end{lemma}

\begin{lemma}[Collins--Tosatti {\cite{CT15}}]\label{fact:null-locus}
Let $X$ be in Fujiki's class $\mathcal C$, and let $\alpha\in H^{1,1}_{BC}(X,\R)$ be a nef class such that $\int_Y\alpha^{\dim Y}>0$ for every irreducible compact analytic subset $Y\subset X$ of positive dimension, including $Y=X$.
Then $\alpha$ is a K\"ahler class.
\end{lemma}

\begin{proof}
By \cite[Theorem~1.1]{CT15}, the non-K\"ahler locus of $\alpha$ is the union of the sets $Y\ne X$ with $\int_Y\alpha^{\dim Y}=0$, so it is empty.
By \cite[Theorem~2.2]{CT15}, $\alpha$ contains a closed current $T$ with analytic singularities such that $T\ge\varepsilon h$ for some $\varepsilon>0$.
Its Lelong numbers are positive exactly on the non-K\"ahler locus.
Hence $T$ is a K\"ahler form.
\end{proof}

\begin{lemma}[Boucksom {\cite[Lemma~4.4]{Bou02}}]\label{fact:volume}
Let $X$ be K\"ahler, let $\alpha$ be a nef class on $X$, and let $T$ be a closed positive current in $\alpha$ with absolutely continuous part $T_{ac}$.
Then $\int_XT_{ac}^n\le\int_X\alpha^n$.
\end{lemma}

\subsection{From the extended form to a K\"ahler class}\label{subsec:proof-classes}

We regularize $\widetilde\omega$ and test the resulting class on analytic subsets.

\begin{proof}[Proof of \cref{thm:classes}]
Since $\widetilde\omega$ is smooth on $D$, the regularizations are singular only at finitely many points of $X\setminus D$, where they can be made smooth.
Lower bounds on $D$ survive in the limit, and they give the positivity of $[\widetilde\omega]$ on subvarieties.

Put $E=X\setminus D$.
By \cref{thm:structure}, $E$ is closed and locally pluripolar, and in particular it has measure zero.
Since $X$ is in Fujiki's class $\mathcal C$, there are a compact K\"ahler manifold $X'$ with a K\"ahler form $\eta$ and a holomorphic modification $\pi\colon X'\to X$ \cite[p.~2]{CT15}.
Let $M>0$ be a constant with $\pi^*h\le M\eta$.
Let $\omega$ be a complete K\"ahler form on $D$.
We write $\widetilde\omega=\theta+dd^c\psi$ and $\alpha=[\widetilde\omega]$.
The function $\psi$ is smooth on $D$, because $dd^c\psi=\omega-\theta$ there.

\emph{Step 1: smooth representatives.}
Let $\gamma\ge0$ be a smooth real $(1,1)$-form on $X$ with compact support in $D$ and $\gamma\le\omega$ on $D$.
We show that for every $\varepsilon>0$ there is a smooth form $\vartheta\in\alpha$ with
\begin{equation}\label{eq:smooth-form}
\vartheta\ge\gamma-\varepsilon h .
\end{equation}

Let $\psi_j$ and $\varepsilon_j$ be as in \cref{fact:regularization} for $T=\widetilde\omega$.
Since $\psi_j\ge\psi$, the function $\psi_j$ is locally bounded below on $D$, so the set $\Sigma=\{\psi_j=-\infty\}$ is contained in $E$.
It is a compact analytic subset of $X$, and $\psi_j$ is smooth outside $\Sigma$.
By the hypothesis on $E$, the set $\Sigma$ is finite.
We fix $j$ with $\varepsilon_j\le\varepsilon/3$.

We change $\psi_j$ near the points of $\Sigma$ by a regularized maximum, as in Demailly's proof of \cite[Lemma~6.3]{Dem92}.
Let $a\in\Sigma$.
Choose a coordinate $z$ centered at $a$ with $dd^c\lvert z\rvert^2=h$ at $a$, and a ball $B_a$ in this coordinate on which $\frac23h\le dd^c\lvert z\rvert^2\le\frac32h$ and $\theta=dd^c\theta_a$ with a smooth function $\theta_a$.
We take the closed balls $\overline{B_a}$, $a\in\Sigma$, disjoint from each other and from the support of $\gamma$, and we assume that $z$ and $\theta_a$ are defined near $\overline{B_a}$.
Put $c=\frac23\varepsilon$, so that $\varepsilon_jh\le c\,dd^c\lvert z\rvert^2\le\varepsilon h$ on $B_a$.
The function
\[
u=\theta_a+\psi_j+c\,\lvert z\rvert^2
\]
satisfies $dd^cu=\theta+dd^c\psi_j+c\,dd^c\lvert z\rvert^2\ge0$ on $B_a$, because $\gamma=0$ there.
Hence $u$ is plurisubharmonic on $B_a$.
It is smooth outside $a$, and $u(a)=-\infty$.
Let $B_a'\subset B_a$ be a smaller concentric ball, and let $b$ be a number below the minimum of $u$ on $\overline{B_a}\setminus B_a'$.
Let $u'$ be a regularized maximum of $u$ and $b-2$ with parameter less than $1$ \cite[Chapter~I, Lemma~5.18]{Dem}.
Then $u'$ is smooth and plurisubharmonic on $B_a$, and $u'=u$ on $B_a\setminus B_a'$.

Let $\psi'$ be the function on $X$ that is equal to $u'-\theta_a-c\lvert z\rvert^2$ on $B_a$ for each $a\in\Sigma$ and to $\psi_j$ elsewhere.
It is smooth, and $\vartheta=\theta+dd^c\psi'$ is a smooth form in $\alpha$.
Outside the balls $B_a$, we have $\vartheta\ge\gamma-\varepsilon_jh$.
On $B_a$, we have $\gamma=0$ and $\vartheta=dd^cu'-c\,dd^c\lvert z\rvert^2\ge-\varepsilon h$.
This proves \eqref{eq:smooth-form}.
For $\gamma=0$, it shows that $\alpha$ is nef.

\emph{Step 2: positivity on subvarieties.}
Let $Y\subset X$ be an irreducible compact analytic subset of dimension $k\ge1$, where $Y=X$ is allowed.
We show that $\int_Y\alpha^k>0$.

By the hypothesis on $E$, the set $Y$ is not contained in $E$, so there is a regular point $x$ of $Y$ in $D$.
Let $\chi$ be a smooth function with compact support in $D$, with values in $[0,1]$ and with $\chi(x)=1$, and put $\gamma=\chi\omega$.
Since $Y$ need not be smooth, we integrate over a manifold that maps onto $Y$.
By Remmert's proper mapping theorem \cite[Chapter~II, Theorem~8.8]{Dem}, the images under $\pi$ of the irreducible components of $\pi^{-1}(Y)$ are analytic.
Their union is $Y$, so there is an irreducible component $Y'$ of $\pi^{-1}(Y)$ with $\pi(Y')=Y$.
Let $m\ge k$ be its dimension, let $Y''\to Y'$ be a resolution of singularities, and let $\rho\colon Y''\to X$ be the composition with $\pi$.
We write $\eta$ also for the pullback of $\eta$ to $Y''$.
It is a closed semipositive form that is positive on a dense open set.

The current $\rho_*(\eta^{m-k})$ on $X$ is closed and positive, it has bidimension $(k,k)$, and its support lies in $Y$.
By \cite[Chapter~III, Corollary~2.14]{Dem}, it is equal to $c_Y[Y]$ for a constant $c_Y\ge0$.
The map $\rho\colon Y''\to Y$ is surjective.
Hence the set of points of $Y''$ over the regular part of $Y$ at which $\rho$ has rank $k$ is dense and open.
It contains a point at which $\eta$ is positive and $\chi\circ\rho>0$.
At this point, $\rho^*\gamma^k\wedge\eta^{m-k}$ is positive, so
\begin{equation}\label{eq:mass-positive}
c_Y\int_Y\gamma^k=\int_{Y''}\rho^*\gamma^k\wedge\eta^{m-k}>0 .
\end{equation}
In particular, $c_Y>0$.

Let $\varepsilon>0$, and let $\vartheta\in\alpha$ be a form as in \eqref{eq:smooth-form}.
On $Y''$, we have $\rho^*\vartheta+M\varepsilon\eta\ge\rho^*(\vartheta+\varepsilon h)\ge\rho^*\gamma\ge0$, and hence
\[
\int_{Y''}(\rho^*\vartheta+M\varepsilon\eta)^k\wedge\eta^{m-k}\ge\int_{Y''}\rho^*\gamma^k\wedge\eta^{m-k} .
\]
The forms on the left are closed, so we can replace $\vartheta$ by $\theta$ without changing the integral.
For $\varepsilon\to0$, we obtain
\[
c_Y\int_Y\alpha^k=\int_{Y''}\rho^*\theta^k\wedge\eta^{m-k}\ge\int_{Y''}\rho^*\gamma^k\wedge\eta^{m-k}>0 .
\]

\emph{Step 3: proof of \ref{it:cl-kahler} and \ref{it:cl-class}.}
By Steps 1 and 2 and \cref{fact:null-locus}, $\alpha$ is a K\"ahler class.
In particular, $X$ is K\"ahler.
Since $E$ has measure zero, the absolutely continuous part of $\widetilde\omega$ is equal to $\omega$ almost everywhere, and \cref{fact:volume} gives $\int_D\omega^n\le\int_X\alpha^n$.

\emph{Step 4: proof of \ref{it:cl-all}.}
Let $\kappa$ be a K\"ahler form in the given class, and let $\omega_1$ be a complete K\"ahler form on $D$.
Let $\theta_1$ be a smooth form in $[\widetilde\omega_1]$.
For small $t>0$, the form $\kappa-t\theta_1$ is positive on $X$, and we put
\[
\omega_t=(\kappa-t\theta_1)|_D+t\omega_1 .
\]
This is a complete K\"ahler form on $D$, because $\omega_t\ge t\omega_1$.
Since $E$ has measure zero, $\widetilde\omega_t=\kappa-t\theta_1+t\widetilde\omega_1$, so $[\widetilde\omega_t]=[\kappa]$.
Moreover,
\[
\int_D\omega_t^n\ge\int_X(\kappa-t\theta_1)^n\longrightarrow\int_X\kappa^n\qquad(t\to0).
\]
Together with \ref{it:cl-class}, this gives the assertion on the supremum.
\end{proof}

For example, let $X$ be a compact K\"ahler manifold of dimension $n\ge2$ and $D$ the complement of a nonempty finite set.
Then $\widehat D=X$ by \cref{lem:small}, and the construction in \cref{ex:blow-up} gives a complete K\"ahler form on $D$.
We do not know whether the assumption that $X$ is in Fujiki's class $\mathcal C$ can be omitted in \cref{thm:classes} for $n\ge3$.

\subsection{The hypothesis on analytic subsets}\label{subsec:hypothesis}

We show that, if $X\setminus D$ contains a compact curve, then $X$ need not be K\"ahler, and $[\widetilde\omega]$ need not be a K\"ahler class (\cref{tab:hypotheses}).
Both examples come from threefolds with one ordinary double point.

\begin{table}[ht]
\centering
\caption{The conclusions of \cref{thm:classes} for a compact connected manifold $X$ and an open set $D$ with a complete K\"ahler form and $\widehat D=X$.}
\label{tab:hypotheses}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}@{}}
\toprule
Further assumption & $X$ is K\"ahler & all $[\widetilde\omega]$ are K\"ahler \\
\midrule
$X$ is in class $\mathcal C$, and $X\setminus D$ contains no compact analytic subset of positive dimension & yes (\cref{thm:classes}) & yes (\cref{thm:classes}) \\
$\dim X=2$ & yes (\cref{thm:surfaces}) & yes (\cref{thm:surfaces}) \\
$X$ is in class $\mathcal C$, $\dim X=3$, and $X\setminus D$ is a smooth rational curve & can fail (\cref{ex:hypothesis}~\ref{it:ex-cubic}) & can fail (\cref{ex:hypothesis}~\ref{it:ex-quadric}) \\
\bottomrule
\end{tabular}
\end{table}

\begin{example}\label{ex:hypothesis}
Let $Z\subset\mathbb P^4$ be a hypersurface whose only singular point is an ordinary double point $o$.
Let $\nu\colon X\to Z$ be a \emph{small resolution}.
This means that $X$ is a compact complex threefold, that $C=\nu^{-1}(o)$ is a smooth rational curve, and that $\nu$ maps $D=X\setminus C$ biholomorphically onto $Z\setminus\{o\}$.
Every such $Z$ has a small resolution, and $X$ is a Moishezon manifold (Werner \cite[Chapters~I and~III]{Wer87}).
Hence $X$ is in Fujiki's class $\mathcal C$.
By \cref{lem:small}, we have $\widehat D=X$.

\emph{A complete K\"ahler form.}
Let $x_0,\dots,x_4$ be homogeneous coordinates with $o=[1:0:0:0:0]$, and put $t=\log\sum_{i=1}^4\lvert x_i/x_0\rvert^2$ and $\phi=-\log(-t)$ near $o$.
As in \eqref{eq:loglog}, $\phi$ is plurisubharmonic and $dd^c\phi\ge d\phi\wedge d^c\phi$ outside $o$.
Let $\chi$ be a cutoff function that is $1$ near $o$.
For small $\varepsilon>0$, the form $\omega_{FS}+\varepsilon\,dd^c(\chi\phi)$ is positive on $\mathbb P^4\setminus\{o\}$, because $dd^c(\chi\phi)-\chi\,dd^c\phi$ is smooth.
Hence
\[
\omega=\nu^*\bigl(\omega_{FS}+\varepsilon\,dd^c(\chi\phi)\bigr)
\]
is a K\"ahler form on $D$.
It is complete, because $\phi\circ\nu\to-\infty$ at $C$ and $\omega\ge\varepsilon\,d(\phi\circ\nu)\wedge d^c(\phi\circ\nu)$ near $C$.

\emph{Its class.}
The function $\phi\circ\nu$ is plurisubharmonic near $C$, so $T=\nu^*\omega_{FS}+\varepsilon\,dd^c((\chi\phi)\circ\nu)$ is a closed current on $X$ that is positive near $C$ and equal to $\omega$ on $D$.
By \cref{thm:structure}, $\widetilde\omega$ is closed, so $T-\widetilde\omega$ is a closed positive current of bidimension $(2,2)$ with support in the curve $C$.
It is zero by \cite[Chapter~III, Corollary~2.11]{Dem}.
Hence $[\widetilde\omega]=[\nu^*\omega_{FS}]$.
Since $\int_C\nu^*\omega_{FS}=0$, this class is not a K\"ahler class.

\begin{enumerate}
\item\label{it:ex-quadric} Let $Z$ be the quadric cone $\{x_1x_4=x_2x_3\}$. Then
\[
X=\{([x_0:\dots:x_4],[\lambda_0:\lambda_1])\in\mathbb P^4\times\mathbb P^1:\ x_1\lambda_0+x_2\lambda_1=x_3\lambda_0+x_4\lambda_1=0\}
\]
with the first projection is a small resolution of $Z$. The manifold $X$ is projective, but $[\widetilde\omega]$ is not a K\"ahler class.
\item\label{it:ex-cubic} Let $Z$ be the cubic $\{x_0Q(x_1,\dots,x_4)+F(x_1,\dots,x_4)=0\}$ with homogeneous polynomials $Q$ of degree two and $F$ of degree three, such that $\{Q=0\}$ is a smooth quadric in $\mathbb P^3$ that meets $\{F=0\}$ transversally. Its only singular point is $o$, which is an ordinary double point. By a theorem of Werner \cite[Theorem~4.3]{Wer87}, $Z$ has a small resolution $X$ that is not projective, and a small resolution that is K\"ahler is projective \cite[Chapter~III]{Wer87}. Hence $X$ is not K\"ahler.
\end{enumerate}
\end{example}
\section{Surfaces}\label{sec:surfaces}

In dimension two, the hypotheses of \cref{thm:classes} on $X$ and on analytic subsets follow from $\widehat D=X$.

\begin{lemma}\label{lem:hypersurface}
Let $X$ be a complex manifold and $D\subset X$ an open set with $\widehat D=X$.
Then $X\setminus D$ contains no closed complex hypersurface of $X$.
\end{lemma}

\begin{proof}
Let $H\subset X\setminus D$ be a closed complex hypersurface.
Every point of $X$ is contained in a coordinate ball $B$ in which $H\cap B$ is empty or the zero set of a holomorphic function $f$.
The set $B\setminus H$ is Stein, because it is biholomorphic to the closed submanifold $\{(z,\zeta):\zeta f(z)=1\}$ of $B\times\C$ or equal to $B$.
Hence $X\setminus H$ is a locally Stein open set that contains $D$, and $\widehat D\subset X\setminus H\ne X$.
\end{proof}

\begin{proof}[Proof of \cref{thm:surfaces}]
Let $\omega$ be a complete K\"ahler form on $D$.
By \cref{thm:structure}, $\widetilde\omega$ is a closed positive current on $X$.
Its absolutely continuous part is equal to $\omega$ on $D$, so $\int_X\widetilde\omega_{ac}^2\ge\int_D\omega^2>0$.
Boucksom proved in \cite[Section~4.4.2]{Bou02} that a compact complex surface with such a current is K\"ahler.
In particular, $X$ is in Fujiki's class $\mathcal C$.

A compact analytic subset of positive dimension in $X\setminus D$ would contain an irreducible compact curve, because $D\ne\varnothing$.
This contradicts \cref{lem:hypersurface}.
Hence \cref{thm:classes} applies.
\end{proof}

\begin{corollary}\label{cor:small}
Let $X$ be a compact connected complex surface that is not K\"ahler, and let $E\subset X$ be a closed set of two-dimensional Hausdorff measure zero.
Then $X\setminus E$ has no complete K\"ahler metric.
\end{corollary}

\begin{proof}
For $D=X\setminus E$, we have $\widehat D=X$ by \cref{lem:small}.
If $D$ had a complete K\"ahler metric, then $X$ would be K\"ahler by \cref{thm:surfaces}.
\end{proof}

\begin{example}\label{ex:hopf}
The condition on the Hausdorff measure cannot be replaced by finite two-dimensional measure.
Let $X=(\C^2\setminus\{0\})/\langle z\mapsto2z\rangle$ be a Hopf surface, and let $E$ be the image of $\{z_1=0\}$, which is an elliptic curve.
The map $(z_1,z_2)\mapsto(z_2/z_1,z_1)$ induces a biholomorphic map of $X\setminus E$ onto $\C\times(\C^*/\langle\zeta\mapsto2\zeta\rangle)$, which has a complete flat K\"ahler metric.
In this case $D=X\setminus E$ is locally Stein, and $\widehat D=D$.
\end{example}


\begin{thebibliography}{99}
\bibitem{A26} R. Adachi, \emph{The Ohsawa--Takegoshi extension theorem on bounded complete K\"ahler domains}, hexagon:2612.07121v2 (2026).
\bibitem{Al98} L. Alessandrini, \emph{Curves which are obstructions to the existence of K\"ahler metrics on threefolds}, Rend. Mat. Appl. (7) 18 (1998), 683--706.
\bibitem{AB08} L. Alessandrini and G. Bassanelli, \emph{Wedge product of positive currents and balanced manifolds}, Tohoku Math. J. (2) 60 (2008), 123--134.
\bibitem{Bou02} S. Boucksom, \emph{On the volume of a line bundle}, Internat. J. Math. 13 (2002), 1043--1063; arXiv:math/0201031v1.
\bibitem{CT15} T. C. Collins and V. Tosatti, \emph{K\"ahler currents and null loci}, Invent. Math. 202 (2015), 1167--1198; arXiv:1304.5216v5.
\bibitem{Dem92} J.-P. Demailly, \emph{Regularization of closed positive currents and intersection theory}, J. Algebraic Geom. 1 (1992), 361--409.
\bibitem{Dem} J.-P. Demailly, \emph{Complex analytic and differential geometry}, version of June 21, 2012, \url{https://www-fourier.univ-grenoble-alpes.fr/~demailly/manuscripts/agbook.pdf}.
\bibitem{DP04} J.-P. Demailly and M. P\u{a}un, \emph{Numerical characterization of the K\"ahler cone of a compact K\"ahler manifold}, Ann. of Math. (2) 159 (2004), 1247--1274; arXiv:math/0105176v2.
\bibitem{Di86} K. Diederich, \emph{Complete K\"ahler domains. A survey of some recent results}, in: Contributions to Several Complex Variables, Aspects Math. E9, Vieweg, Braunschweig, 1986, 69--87.
\bibitem{DF82} K. Diederich and J. E. Forn\ae ss, \emph{Thin complements of complete K\"ahler domains}, Math. Ann. 259 (1982), 331--341.
\bibitem{DF84} K. Diederich and J. E. Forn\ae ss, \emph{On the nature of thin complements of complete K\"ahler metrics}, Math. Ann. 268 (1984), 475--495.
\bibitem{DP81} K. Diederich and P. Pflug, \emph{\"Uber Gebiete mit vollst\"andiger K\"ahlermetrik}, Math. Ann. 257 (1981), 191--198.
\bibitem{DG60} F. Docquier and H. Grauert, \emph{Levisches Problem und Rungescher Satz f\"ur Teilgebiete Steinscher Mannigfaltigkeiten}, Math. Ann. 140 (1960), 94--123.
\bibitem{Gr56} H. Grauert, \emph{Charakterisierung der Holomorphiegebiete durch die vollst\"andige K\"ahlersche Metrik}, Math. Ann. 131 (1956), 38--75.
\bibitem{Ha74} R. Harvey, \emph{Removable singularities for positive currents}, Amer. J. Math. 96 (1974), 67--78.
\bibitem{Hi74} A. Hirschowitz, \emph{Pseudoconvexit\'e au-dessus d'espaces plus ou moins homog\`enes}, Invent. Math. 26 (1974), 303--322.
\bibitem{Hi75} A. Hirschowitz, \emph{Le probl\`eme de L\'evi pour les espaces homog\`enes}, Bull. Soc. Math. France 103 (1975), 191--201.
\bibitem{Jo78} B. Josefson, \emph{On the equivalence between locally polar and globally polar sets for plurisubharmonic functions on $\C^n$}, Ark. Mat. 16 (1978), 109--115.
\bibitem{LMP92} N. Levenberg, G. Martin, and E. A. Poletsky, \emph{Analytic disks and pluripolar sets}, Indiana Univ. Math. J. 41 (1992), 515--532.
\bibitem{Mi74} Y. Miyaoka, \emph{Extension theorems for K\"ahler metrics}, Proc. Japan Acad. 50 (1974), 407--410.
\bibitem{Oh80b} T. Ohsawa, \emph{On complete K\"ahler domains with $C^1$-boundary}, Publ. Res. Inst. Math. Sci. 16 (1980), 929--940.
\bibitem{Oh01} T. Ohsawa, \emph{On the extension of $L^2$ holomorphic functions V. Effects of generalization}, Nagoya Math. J. 161 (2001), 1--21.
\bibitem{Sh72} B. Shiffman, \emph{Extension of positive line bundles and meromorphic maps}, Invent. Math. 15 (1972), 332--347.
\bibitem{Siu76} Y.-T. Siu, \emph{Every Stein subvariety admits a Stein neighborhood}, Invent. Math. 38 (1976), 89--100.
\bibitem{Siu78} Y.-T. Siu, \emph{Pseudoconvexity and the problem of Levi}, Bull. Amer. Math. Soc. 84 (1978), 481--512.
\bibitem{Wan23} Xieping Wang, \emph{On the Ohsawa--Takegoshi $L^2$ extension theorem and removable singularities of plurisubharmonic functions}, Anal. PDE 19 (2026), no.~7, 1395--1416; arXiv:2304.11007v3. Numbers refer to the arXiv version.
\bibitem{Wer87} J. Werner, \emph{Small resolutions of special three-dimensional varieties}, dissertation, Bonn, 1987; English translation by N. Addington and S. Venter, arXiv:2208.01383v2. Numbers of theorems refer to the translation.
\end{thebibliography}
\end{document}